\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{24,65,103}
\usepackage[colorlinks=true,allcolors=inkblue,bookmarksnumbered,
  pdftitle={A positive lower density of real Hadamard orders},
  pdfauthor={Caden Young},
  pdfkeywords={Hadamard matrices, weighing matrices, lower density, primes, sieve methods}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathsf T}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\enspace}
\allowdisplaybreaks[1]
\title[Positive density of Hadamard orders]{A positive lower density of\\ real Hadamard orders}
\author{Caden Young}
\date{}

\begin{document}
\begin{abstract}
We prove that the orders of real Hadamard matrices have positive
lower density. More precisely, for all sufficiently large $X$, at
least $cX$ distinct odd integers $m\le X$ admit a Hadamard matrix
of order $64m$, where $c>0$ is an absolute constant. We construct
weighing matrices whose columns fall into classes of equal size,
with one nonzero entry per class in each row. For a fixed number
of classes these sizes add. We combine a small power of two with
a second size equal to eight times an odd integer. Two second
moment estimates count the distinct orders obtained in this way.
\end{abstract}
\maketitle

\section{Introduction}

Write $H(v)$ if there is a matrix $A\in\{-1,1\}^{v\times v}$
with $AA^\T=vI_v$. How many distinct orders $v$ occur up to $x$?
Put
\[
                    D(x)=\#\{1\le v\le x:H(v)\}.
\]
Every Hadamard order greater than two is divisible by four. The
Hadamard conjecture would therefore give $D(x)=x/4+O(1)$.

\begin{theorem}\label{thm:main}
There are absolute constants $\delta>0$ and $x_0$ such that
\[
                    D(x)\ge\delta x\qquad(x\ge x_0).
\]
In fact, as $X\to\infty$,
\begin{equation}\label{eq:odd}
         \#\{1\le m\le X:m\text{ odd and }H(64m)\}\gg X .
\end{equation}
\end{theorem}

Thus for a positive proportion of odd integers, six doublings
suffice to reach a Hadamard order. Restricting to odd $m$ in
\eqref{eq:odd} puts all the orders counted there in a single
residue class modulo $128$.

We expect that the constant $\delta$ can be improved substantially.
We make no attempt to optimize it here, since even the asymptotic
formula $D(x)\sim x/4$ would allow infinitely many exceptions.
The remaining challenge is to pass from a positive proportion of
the multiples of four to all of them, as the Hadamard conjecture
requires.

De Launey and Gordon~\cite{DG} studied $D(x)$ by counting products
of known orders. A different approach is to bound the number of
doublings needed for each odd integer. For example,
\cite[Corollary~1.2]{Y} gives $D(x)\gg x/8^{\log^* x}$, even for
symmetric matrices, where $\log^*x$ counts the binary logarithms
needed to reach a value at most two. The denominator still tends
to infinity. Here we allow the odd part to vary and keep the
number of doublings fixed.

\subsection{Adding widths}
Suppose the columns of a weighing matrix can be partitioned into
$t$ classes of size $b$ so that each row has one nonzero entry
in each class. We call $b$ the width. If $H(b)$ holds, we can
fill the zeros to obtain $H(tb)$. The important point is that
at a fixed $t$ we can add widths by taking direct sums.

For $t=8n$ we obtain two widths. One is a small power of two,
available for every $n$ by the packet method of
Kolpakov~\cite{K}. The other has exactly three factors of two.
We obtain it for many odd $n$ by pairing the rows of four
weighing matrices. This second width can be quite large, but
the greatest common divisor of the two widths divides eight.
Consequently their nonnegative integer combinations include
$8p$ for every sufficiently large prime $p$. For suitable $p$
we can also construct a Hadamard matrix of order $8p$. Filling
the classes now gives order $64pn$.

We count distinct integers twice. In Sections~\ref{sec:parameters}--%
\ref{sec:moment} we show that the construction of the second
width gives $\gg Z$ distinct odd $n$ between $5Z$ and $17Z$.
In Section~\ref{sec:finish} we choose the scale $Z$ separately
for each $p$ and count distinct products $pn$. The lower bound
on the number of prime tuples uses the complexity-one case of
Green and Tao's theorem~\cite{GT}. For pairs of primes in one
variable we need only upper bounds.

Except in the appendix, logarithms are natural. We write
$\nu_2(b)$ for the exponent of two in $b$, $(a,b)$ for the
greatest common divisor and $[a,b]$ for the least common multiple.
All matrices are real.

\section{Column classes and widths}\label{sec:width}

A \emph{weighing matrix} of weight $t$ is a square matrix $W$
with entries in $\{0,1,-1\}$ and $WW^\T=tI$. Write $R(t,b)$
if there is such a matrix of order $tb$ whose columns carry
$t$ labels, with exactly one nonzero entry of each label in
every row. Since $W^\T W=tI$, each column contains $t$ signs.
Counting signs of any fixed label gives exactly $b$ columns
with that label.

\begin{lemma}\label{lem:rules}
The following three rules hold.
\begin{enumerate}
\item If $R(t,b)$ and $R(t,d)$ hold, then so does $R(t,b+d)$.
\item If $R(t,b)$ and $H(b)$ hold, then $H(tb)$ holds.
\item Suppose a weighing matrix of order $2Nb$ and weight $N$
has $2N$ column labels. If its rows can be paired so that each
pair together sees each label exactly once on its nonzero
entries, then $R(2N,b)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
For the first rule take a direct sum, using the same label set.
For the second, group columns by label and right multiply each
group by a Hadamard matrix of order $b$. Only one sign contributes
to each output entry and the row Gram matrix is multiplied by $b$.

For the third, the original rows $r,s$ of a pair have disjoint
supports, since a shared column would repeat a label. Replace
them by $r+s,r-s$. Both new rows have the union of the original
supports, with one sign of each label. Applying this transformation
to every pair doubles the weight and preserves orthogonality.
\end{proof}

\begin{lemma}\label{lem:dyadic}
Uniformly for positive integers $N\le U$, as $U\to\infty$, there
is a power of two $d_0$ such that
\begin{equation}\label{eq:dyadic}
                  R(2N,d_0),\qquad d_0\le(\log\log U)^{o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:packet} in the appendix we can take a polynomial
matrix $P(z)=\sum_{i=0}^{N-1}P_i z^i$ of order $2d_0$ with
$P(z)P(z^{-1})^\T=2NI$ and $2d_0\le(\log\log U)^{o(1)}$ a
power of two. In every $P_i$ each row has one sign of each of
two fixed column colors and zeros elsewhere. Let $S$ be the
cyclic shift of order $N$. Then
\[
                       W=\sum_{i=0}^{N-1}S^i\otimes P_i
\]
has row Gram matrix $2NI$ since $S^\T=S^{-1}$. Label each column
by its block column and its color. Each block row contains every
coefficient once, in a different block column. This gives the
$2N$ required labels.
\end{proof}

\begin{corollary}\label{cor:largepower}
For all sufficiently large $U$, if $1\le v\le U$ and
$2^{\nu_2(v)}\ge(\log\log U)^{1/3}$, then $H(v)$ holds.
\end{corollary}

\begin{proof}
Write $v=2^j m$ with $m$ odd. Apply Lemma~\ref{lem:dyadic} at
$N=m$. A Sylvester matrix of order $d_0$ gives $H(2d_0m)$ by
Lemma~\ref{lem:rules}. Since $2d_0\le 2^j$ for large $U$, we
can tensor with a Sylvester matrix of order $2^j/(2d_0)$.
\end{proof}

\section{Pairing rows in four weighing matrices}\label{sec:pair}

We divide each of four Hadamard matrices into square blocks of
side $s$. Two pairs of these matrices will have the property
that every block of one commutes with every block of the other.
We use $s=4$, although the construction also works for $s=1$.

For an odd prime $q$ we use a conference matrix $C$ of order
$q+1$, with zero diagonal, signs elsewhere and $CC^\T=qI$.
In the Paley construction~\cite{Paley}, the finite part is
$(\chi(i-j))_{i,j\in\mathbb F_q}$ for the quadratic character
$\chi$, with $\chi(0)=0$. Adjoin a last row and column of ones
with zero corner. The finite row sums vanish, and two different
finite rows have inner product $-1$ before adjoining the last
column. Indeed the ratios $(i-j)/(i'-j)$ for $j\ne i'$ run
through all field elements other than one.

\begin{lemma}\label{lem:pair}
Let $q$ be an odd prime and $\ell,c$ positive integers with
$\ell\ge3c$. Put
\[
 r=\ell-c,\quad t=(q+1)\ell,\quad a=t-2c,\quad N=t-c,\quad d=[c,r].
\]
For $j=\ell,a,r,c$ suppose $H_j$ is a Hadamard matrix of order
$sj$, divided into $j$ by $j$ blocks of side $s$. Suppose the
blocks of $H_\ell$ commute with those of $H_r$, and the blocks
of $H_a$ commute with those of $H_c$. Then
\begin{equation}\label{eq:pair}
                              R(2sN,4d).
\end{equation}
\end{lemma}

\begin{proof}
\step{A block identity.}
Let $P$ have $m$ by $m$ blocks of side $s$ and $K$ have $d$ by
$d$ blocks of side $s$. On triples $(z,i,h)$ with coordinates
of sizes $m,d,s$, let $\widehat P$ act on $(z,h)$ fixing $i$,
and let $\widehat K$ act on $(i,h)$ fixing $z$. In their product
the block from $(z',i')$ to $(z,i)$ is $P_{zz'}K_{ii'}$.
Thus $\widehat P$ and $\widehat K$ commute if the blocks commute
across the two inputs. In this case, if $PP^\T=vI$ and
$KK^\T=wI$, then
\begin{equation}\label{eq:block}
 \mathcal W(P,K)=
 \begin{pmatrix}
       \widehat P&\widehat K\\
       \widehat K^\T&-\widehat P^\T
 \end{pmatrix},
 \qquad
 \mathcal W(P,K)\mathcal W(P,K)^\T=(v+w)I .
\end{equation}
The upper right Gram block is
$\widehat P\widehat K-\widehat K\widehat P$.
The diagonal blocks follow from the row and column Grams.

For $j=r,c$ take $K_j=I_{d/j}\otimes H_j$. Color its $d$ block
columns by position within a copy, from $1$ to $j$. In both
$K_j$ and $K_j^\T$ each row sees one full group of $s$ signs
in each color.

\step{Lists of omitted labels.}
Start with $2N$ base labels. Each will give $s$ actual labels.
Partition the base labels into four sets $A,B,E,F$ of sizes
$a,a,c,c$. Divide $A\cup E\cup F$ into $q+1$ groups of size
$\ell$, with $E,F$ in the first group. In each group we make
a list of $\ell$ subsets of size $c$ in which each point occurs
$c$ times.

In the first group list $E$ and $F$ each $c$ times. On the
remaining $\ell-2c\ge c$ points take the cyclic intervals of
size $c$, one for each starting point. Use the same interval
construction on all $\ell$ points of each other group. Deleting
the copies of $E,F$ leaves a list of $a$ subsets of $A$, still
with degree $c$ at each point. Make corresponding lists for
$B\cup E\cup F$.

For any list of $m$ sets on $m$ points, all of size $j$ and
with each point used $j$ times, there are $j$ bijections from
positions to points whose values at each position give its set.
Indeed the incidence graph is regular bipartite, so successive
applications of Hall's theorem partition its edges into perfect
matchings. Repeated sets have separate vertices.

\step{The two larger matrices.}
Take $P=C\otimes H_\ell$ with $C$ a conference matrix of order
$q+1$. By \eqref{eq:block}, $\mathcal W(P,K_r)$ has order
$2std$ and weight $s(q\ell+r)=sN$. Use $A\cup E\cup F$ for
both halves of its columns. In each group take the complements
of the prescribed sets within that group. The resulting list
has set size and degree $r$, so it gives $r$ bijections.

A column in either half has coordinates $(g,z,i,h)$ where $g$
is the group, $z$ is a position in it, $1\le i\le d$ and
$1\le h\le s$. Its base label is the value at $z$ of the
bijection selected by the color of $i$ in $K_r$ for group $g$.
Append the last \emph{column} coordinate $h$ to the base label.

Consider a row $(g,z,i,h)$ in either half. In the part involving
$\widehat P$ or $\widehat P^\T$, the coordinate $i$ stays fixed.
The row therefore sees every base label of every other group by
the corresponding bijection. Each occurs with all $s$ last
coordinates exactly once since every nonzero block of $P$ is
full. In the other part the row sees the $r$ base labels in
group $g$ outside the prescribed set at $z$, again with every
last coordinate exactly once. The row thus omits just that set
from $A\cup E\cup F$. There are $2sd$ rows per list position.
Make a second matrix with $B$ in place of $A$.

\step{The two smaller matrices.}
Use two copies of $\mathcal W(H_a,K_c)$, each of order $2sad$
and weight $s(a+c)=sN$. Label the left columns by $A$ and
the right columns by $B$. In each half use the $c$ bijections
for the list on the corresponding $a$ points, now taking the
sets themselves. Again the color of $i$ selects the bijection,
and we append the last column coordinate.

The top rows see all of $A$ and one listed subset of $B$.
The bottom rows see all of $B$ and one listed subset of $A$.
Each of the last coordinates occurs exactly once for each
base label seen. Across the two copies each pattern occurs
$2sd$ times per list position.

\step{Pairing.}
Take the direct sum of the four matrices. A row of the first
large matrix missing $S\subseteq A$ sees
$(A\setminus S)\cup E\cup F$. Its complement is $B\cup S$,
available in the small matrices with the required multiplicity.
The same applies with $A,B$ interchanged. Pair the rows missing
$E$ in one large matrix with those missing $F$ in the other,
in both directions. Each exceptional omission occurs $2sdc$
times in each large matrix.

This pairs the rows on all $2sN$ actual labels. The order is
$4sd(t+a)=8sdN$. The third rule of Lemma~\ref{lem:rules}, with
initial weight $sN$, gives \eqref{eq:pair}.
\end{proof}

\subsection{Commuting blocks of side four}

\begin{lemma}\label{lem:quaternion}
For each odd positive integer $w$ such that $2w-1$ is prime
there are Hadamard matrices $X_w,Y_w$ of order $4w$ with the
following property. Every block of side four of any $X_w$
commutes with every such block of any $Y_{w'}$, even for
different parameters. We may also include $X_1$.
\end{lemma}

\begin{proof}
Put $p=2w-1$, so $p\equiv1\pmod4$. We first put the symmetric
conference matrix of order $2w$ in the form
\begin{equation}\label{eq:conf}
       \begin{pmatrix} A&B\\ B&-A\end{pmatrix},
       \qquad AB=BA,\qquad A^2+B^2=pI ,
\end{equation}
with $A,B$ symmetric. Index the rows and columns by the lines
in $\mathbb F_p^2$, choosing one nonzero representative $x$ of
each line. The entries are $\chi(\det(x,y))$. Representatives
$(j,1)$ and $(1,0)$ give the conference matrix above, since
$\chi(-1)=1$. Changing the representatives conjugates the
matrix by a diagonal sign matrix.

Choose a nonsquare $\lambda$ and put
$T(x_1,x_2)=(\lambda x_2,x_1)$. Since $T^2=\lambda I$ and
$\lambda$ is a nonsquare, $T$ pairs the lines without fixed
points. Take representatives $x_1,\ldots,x_w$ of one line
from each pair, followed by $Tx_1,\ldots,Tx_w$. Applying $T$
to both arguments multiplies the character of the determinant
by $\chi(-\lambda)=-1$. Applying it to one argument gives the
same character whichever argument we choose, since
$\det(Tx,y)=-\det(x,Ty)$. This gives the block form. Squaring
the conference matrix gives the identities in \eqref{eq:conf}.

For $e$ in the basis $1,\mathbf i,\mathbf j,\mathbf k$ of the
real quaternions let $L_e,R_e$ denote left and right multiplication
by $e$. In either family $M_e$ the four matrices are signed
permutation matrices with disjoint supports. For $e\ne f$,
\[
                   M_eM_f^\T+M_fM_e^\T=0 .
\]
Indeed the transpose corresponds to multiplication by the
conjugate, and
$e\bar f+f\bar e=\bar e f+\bar f e=0$. Form the matrix
\begin{equation}\label{eq:quat}
 (A+I)\otimes M_1+(A-I)\otimes M_{\mathbf i}
          +B\otimes M_{\mathbf j}+B\otimes M_{\mathbf k}.
\end{equation}
The four coefficient matrices are sign matrices, since $A$
has zero diagonal and signs elsewhere and $B$ is full.
The four supports therefore give a sign in every position
of \eqref{eq:quat}. The coefficients are symmetric and commute,
so all mixed terms in the row Gram matrix vanish. The sum of
the coefficient squares is $2(A^2+B^2+I)=4wI$.

Using $L_e$ gives $X_w$ and using $R_e$ gives $Y_w$.
Associativity makes every left multiplication commute with
every right multiplication. Finally take $X_1=\sum_e L_e$,
whose row Gram matrix is $4I$ by the same identities.
\end{proof}

\subsection{An auxiliary prime construction}

\begin{lemma}\label{lem:aux}
If $p$ is an odd prime and $H(p-1)$ holds, then $H(4p)$ holds.
\end{lemma}

\begin{proof}
Use disjoint sets $A,B,E,F$ of sizes $p-1,p-1,1,1$. Take a
conference matrix of order $p+1$ on $A\cup E\cup F$ and another
on $B\cup E\cup F$. For a Hadamard matrix $J$ of order $p-1$
take also
\[
                 \mathcal W(J,[1])=
                 \begin{pmatrix}J&I\\ I&-J^\T\end{pmatrix},
\]
with left labels $A$ and right labels $B$. The three matrices
have weight $p$ and total order $4p$. In their direct sum
each conference row misses its own label within its label set.
For $z\in A$ the row missing $z$ pairs with the row seeing
$B\cup\{z\}$ in $\mathcal W$, and likewise with $A,B$
interchanged. Pair the two exceptional omissions in each
conference matrix with the opposite omissions in the other.
This gives $R(2p,2)$ by Lemma~\ref{lem:rules}. Filling with the
order-two Walsh matrix gives $H(4p)$.
\end{proof}

\section{The parameters to count}\label{sec:parameters}

For a large real number $Z$ put
\[
        Y=\exp(\sqrt{\log Z}),\qquad
        \Delta=2^{\lceil\log_2(\log Z)\rceil}.
\]
Thus $\log Z\le\Delta<2\log Z$. We will prove the following
estimate at every sufficiently large scale.

\begin{lemma}\label{lem:supply}
There are $\gg Z$ distinct odd integers $n\in[5Z,17Z]$ for
which some positive integer $b$ satisfies
\begin{equation}\label{eq:supply}
           R(8n,b),\qquad \nu_2(b)=3,\qquad b\le48Y^2 .
\end{equation}
\end{lemma}

\subsection{Three small primes}
Choose odd integers $u\in[Y,2Y]$ and $v\in[2Y,3Y]$, put
$L=u+2v$ and require
\begin{equation}\label{eq:forms}
                   2u-1,\qquad 2v-1,\qquad 2L-1
\end{equation}
to be prime. There are $\gg Y^2/(\log Y)^3$ such pairs.
Indeed, setting $u=2i+1$ and $v=2j+1$ gives the affine forms
\[
                   4i+1,\qquad 4j+1,\qquad 4i+8j+5 .
\]
Their linear parts are pairwise nonproportional, so the system
has complexity at most one by taking the other two forms in
singleton classes. At an odd prime $p$ the three zero sets
are nonparallel lines with no common point. They exclude
$3p-3$ of the $p^2$ points. The local factor is therefore
\[
      \frac{1-(3p-3)/p^2}{(1-1/p)^3}=1+\frac1{(p-1)^3}.
\]
At two the factor is eight. In particular the local product
converges to a positive number.

The unconditional complexity-one case of Green and
Tao~\cite[Corollary~1.7]{GT} applies on our box of area
comparable to $Y^2$ with all three values comparable to $Y$.
The count weighted by the product of the three von Mangoldt
functions is $\gg Y^2$. The contribution from proper prime
powers is $O(Y^{3/2}(\log Y)^4)$, since fixing one form leaves
$O(Y)$ choices. On prime triples each weight is $O((\log Y)^3)$,
giving the asserted lower bound.

\subsection{A prime in a progression}
For $V$ large, $k\le(\log V)^2$ and $(a,k)=1$, we use
\begin{equation}\label{eq:sw}
   \#\{V\le q\le2V:q\text{ prime},\ q\equiv a\pmod k\}
                \gg\frac{V}{\varphi(k)\log V}.
\end{equation}
This is the Siegel--Walfisz theorem, with $\varphi$ denoting
Euler's totient. It also follows by retaining one modulus in
Wu and Xi~\cite[Lemma~2.1]{WX}, with error exponent five and
a fixed nonzero smooth weight between zero and one supported
in $(1,2)$.

For each pair $u,v$ choose a prime $q\in[Z/Y,2Z/Y]$ satisfying
\begin{equation}\label{eq:res}
                     q\equiv 2uL^{-1}-1\pmod{2\Delta}.
\end{equation}
The inverse need only be taken modulo $\Delta$. The residue
is $1$ modulo four since $u,L$ are odd. As
$2\Delta=O(\log(Z/Y))$ and $\varphi(2\Delta)=\Delta$,
\eqref{eq:sw} gives $\gg Z/(Y\Delta\log Z)$ choices uniformly.

\subsection{The resulting width}
Write $Q=(q+1)/2$. Then $QL\equiv u\pmod\Delta$. Put
\begin{equation}\label{eq:n}
                        n=2QL-u=qL+2v .
\end{equation}
This integer is odd and $5Z\le n\le16Z+6Y\le17Z$ since
$5Y\le L\le8Y$. In Lemma~\ref{lem:pair} take
\[
    s=4,\quad \ell=L,\quad c=u,\quad r=2v,\quad
    a=2(QL-u),\quad N=n .
\]
Here $v\ge u$ gives $\ell\ge3c$. The primes in \eqref{eq:forms}
supply $X_L,Y_u,Y_v$ by Lemma~\ref{lem:quaternion}. The integer
$a\asymp Z$ is divisible by $2\Delta$, so Corollary~\ref{cor:largepower}
with $U=40Z$ gives a Hadamard matrix $J_a$ of order $a$.
With $W_2=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
the four inputs are
\[
 H_\ell=X_L,\qquad H_r=W_2\otimes Y_v,\qquad
 H_c=Y_u,\qquad H_a=J_a\otimes X_1 .
\]
The required blocks commute by Lemma~\ref{lem:quaternion}.
Since $d=[u,2v]=2[u,v]$, we obtain $R(8n,b)$ with
\[
               b=4d=8[u,v]\le8uv\le48Y^2,\qquad \nu_2(b)=3 .
\]

Let $T(n)$ count the triples $(u,v,q)$ satisfying these
conditions and giving $n$. We count each triple once,
regardless of the choices of matrices and labels. We have
proved the first moment bound
\begin{equation}\label{eq:first}
             \sum_n T(n)\gg\frac{ZY}{\Delta\log Z\,(\log Y)^3}.
\end{equation}
To obtain Lemma~\ref{lem:supply} we must control how often
different triples give the same integer.

\section{Two uniform sieve bounds}\label{sec:sieve}

For a nonzero integer $k$ put
\[
                          G(k)=\prod_{p\mid k}(1+4/p)
\]
over primes. Then $G$ is submultiplicative and
$G(k)\ll_\eps |k|^\eps$ for every $\eps>0$.
Consider $j=1$ or $2$ integer linear polynomials
$a_i x+b_i$ with $a_i>0$, nonproportional if $j=2$. Put
\[
       K=\begin{cases}
          a_1 & (j=1),\\
          a_1a_2(a_1b_2-a_2b_1) & (j=2).
          \end{cases}
\]

\begin{lemma}\label{lem:sieve}
In any interval of length $M\ge2$ the number of integers at
which all $j$ polynomials take prime values larger than
$M^{1/100}$ is
\begin{equation}\label{eq:sieve}
                         \ll\frac{M}{(\log M)^j}G(K).
\end{equation}
\end{lemma}

\begin{proof}
At primes $3\le p\le M^{1/100}$ not dividing $K$ we exclude
the $j$ distinct roots. Skip all other primes. The arithmetic
large sieve~\cite[Theorem~45]{Tao} with cutoff $\sqrt M$
gives an upper bound with numerator $O(M)$ and denominator
\[
               \sum_{e\le\sqrt M}\prod_{p\mid e}\frac{j}{p-j},
\]
where $e$ runs over squarefree integers formed from the chosen
primes. Without the cutoff the sum is the product of
$(1-j/p)^{-1}$ over these primes, which is
$\gg(\log M)^j/G(K)$ by Mertens' theorem. Indeed the factor
lost at $p\ge5$ dividing $K$ is at most $1+4/p$, and we may
absorb the prime three into the constant.

In the unrestricted sum the weighted mean of $\log e$ is at most
\[
             j\sum_{p\le M^{1/100}}\frac{\log p}{p}
                          \le 0.03\log M
\]
for large $M$, since the fraction of the weight with $p\mid e$
is $j/p$ at each chosen prime. Thus a fixed positive fraction
of the weight remains for $\log e\le\frac12\log M$. This proves
\eqref{eq:sieve}.
\end{proof}

\begin{lemma}\label{lem:weighted}
Fix $C,c_0>0$ and $J\ge0$. Let $x$ run over integers $|x|\le CY$
in one residue class modulo $m\le Y^{1/5}$ for which all $j$
polynomials take prime values at least $c_0Y$. For any integer
$|z|\le CY$,
\begin{equation}\label{eq:weighted}
   \sum_{x\ne z}G(x-z)^J
          \ll_J\frac{Y}{m(\log Y)^j}G(K)G(m)^{O_J(1)} .
\end{equation}
The constants may also depend on $C,c_0$. For the unweighted
count we may include $x=z$.
\end{lemma}

\begin{proof}
The unweighted count follows from Lemma~\ref{lem:sieve} on
substituting the progression. In general expand
\[
       G(x-z)^J=\sum_{\substack{e\mid x-z\\e\ \mathrm{squarefree}}}
                 \prod_{p\mid e}\big((1+4/p)^J-1\big).
\]
The coefficients are nonnegative and at most $A^{\omega(e)}/e$
for a constant $A=A(J)$, where $\omega(e)$ counts distinct
prime factors. At a single point the contribution from
$e>Y^{1/10}$ is at most
\[
         Y^{-1/10}(1+A)^{\omega(|x-z|)}=Y^{-1/10+o(1)}.
\]
Here $(1+A)^{\omega(k)}\ll_{\eps,A} k^\eps$ follows by using
$1+A\le p^\eps$ for all sufficiently large primes. There are
$O(Y/m)$ candidate points, so this tail is negligible even
before imposing primality.

For $e\le Y^{1/10}$ the two congruences, if compatible, give a
progression of step $l=[m,e]$. Under the substitution $x=x_0+ly$
the slopes and, when present, the determinant are each multiplied
by $l$. The new factor in \eqref{eq:sieve} is therefore at most
$G(K)G(m)G(e)$, since $G$ depends only on the prime divisors.
The interval in $y$ has length comparable to
$Y/l\gg Y^{7/10}$, so its logarithm is comparable to $\log Y$.
The prime values in the statement exceed the required threshold.

Using $1/l=(m,e)/(me)$, it remains to bound
\[
       \sum_{e\ \mathrm{squarefree}}
          \frac{A^{\omega(e)}G(e)(m,e)}{e^2}
                       \ll_J G(m)^{O_J(1)} .
\]
The Euler factors are $1+O_J(1/p^2)$ off $m$ and
$1+O_J(1/p)$ on $m$, as required.
\end{proof}

\section{Counting distinct values}\label{sec:moment}

\begin{proof}[Proof of Lemma~\ref{lem:supply}]
We will show that
\begin{equation}\label{eq:second}
          \sum_n T(n)^2
          \ll \frac{ZY^2}{\Delta^2(\log Z)^2(\log Y)^6}.
\end{equation}
For two triples giving the same $n$, equation~\eqref{eq:n} gives
\[
                          qL-q'L'=2(v'-v) .
\]
If $v=v'$, the primes $q,q'$ exceed both $L,L'$ and hence are
equal. All parameters then agree. There are $O(ZY)$ such pairs
even on ignoring the primality conditions. This is negligible
in \eqref{eq:second} since
$\Delta^2(\log Z)^2(\log Y)^6\ll(\log Z)^7=o(Y)$.

\step{The two large primes.}
Suppose $v\ne v'$ and put $h=(L,L')$. Since $h$ is odd, it
divides $v-v'$ and hence $u-u'$. Also
$n-u=2(QL-u)$ is divisible by $2\Delta$, and the same holds
for $n-u'$. Thus
\begin{equation}\label{eq:common}
                        u\equiv u'\pmod{2h\Delta}.
\end{equation}
For fixed $u,v,u',v'$, the first representation places $n$ in
one class modulo $2\Delta L$ by \eqref{eq:res}, and the second
in one class modulo $2\Delta L'$. If compatible, the combined
step is $2\Delta LL'/h$. Use the full interval $[5Z,17Z]$ for
$n$, keeping the original restrictions on the primes.

As functions of the progression index, $q=(n-2v)/L$ and
$q'=(n-2v')/L'$ have slopes $2\Delta L'/h$ and $2\Delta L/h$.
Their determinant up to sign is $4\Delta(v'-v)/h\ne0$. The
interval in the index has length comparable to
$Zh/(\Delta Y^2)=Z^{1-o(1)}$ and both primes exceed its
hundredth root. Every odd prime dividing the product of the
slopes and the determinant divides $LL'(v-v')$. It follows
from Lemma~\ref{lem:sieve} that the number of choices of the
two large primes is
\begin{equation}\label{eq:large}
             \ll \frac{Zh}{\Delta Y^2(\log Z)^2}
                                      G(LL'(v-v')) .
\end{equation}

\step{The small parameters.}
It remains to prove
\begin{equation}\label{eq:small}
             \sum h\,G(LL'(v-v'))
                        \ll\frac{Y^4}{\Delta(\log Y)^6},
\end{equation}
where the sum is over ordered pairs of choices in
\eqref{eq:forms} with $v\ne v'$ satisfying \eqref{eq:common},
and $h=(L,L')$ in each term. We need both the saving
$1/\Delta$ and a bounded average contribution from the
common divisor.

If $h>Y^{1/10}$, ignore primality and the modulus $\Delta$.
Both $L,L'$ are multiples of $h$ and $u\equiv u'\pmod h$.
Thus there are $O(Y^4/h^3)$ choices at each $h$, even for $h$
comparable to $Y$. As $G(LL'(v-v'))\le Y^{o(1)}$, this part
of the sum is
\[
                 \ll Y^{4+o(1)}\sum_{h>Y^{1/10}}h^{-2}
                       \ll Y^{39/10+o(1)},
\]
which suffices since $\Delta\ll(\log Y)^2$.

For a fixed smaller odd $h$ we require only $h\mid L,L'$ and
that $u,u'$ lie in a common class modulo $h\Delta$. We sum over
that class last. By submultiplicativity and the arithmetic-geometric
mean inequality,
\[
        G(LL'(v-v'))\le
              \frac{G(L)^3+G(L')^3+G(v-v')^3}{3}.
\]
For fixed $u,u'$ sum first over $L,L'$. The primes depending
on $L$ are $2L-1$ and $L-u-1$. The determinant is $-2u-1$,
so the factor $G(K)$ in Lemma~\ref{lem:weighted} is
$\ll G(2u+1)$. The same holds for $L'$ with $u'$ in place of $u$.

For the term involving $G(v-v')^3$, fix $L'$ and use
\[
                 2(v-v')=L-(L'+u-u') .
\]
The right side is nonzero and $G(v-v')$ is bounded by $G$
of the right side. We may therefore use \eqref{eq:weighted}
with shift $L'+u-u'$ for $L$ and its unweighted version for
$L'$. For the other two terms use shift zero in the weighted
variable. Each term summed over $L,L'$ is consequently
\[
             \ll\frac{Y^2G(h)^{O(1)}}{h^2(\log Y)^4}
                                      G(2u+1)G(2u'+1).
\]

Now impose primality of $2u-1,2u'-1$. For $u$ apply
\eqref{eq:weighted} with variable $x=2u+1$, prime $x-2$,
shift zero and modulus $2h\Delta\le Y^{1/5}$. Do the same
for $u'$. Since $\Delta$ is a power of two, $G(2h\Delta)\ll G(h)$.
Summing over the $h\Delta$ possible common classes gives, before
the factor $h$, a bound
\[
            \ll\frac{Y^4G(h)^{O(1)}}{h^3\Delta(\log Y)^6}.
\]
Multiplying by $h$ and summing proves \eqref{eq:small}, since
$\sum_{h\ge1}G(h)^{O(1)}/h^2$ converges.

Combining \eqref{eq:large} and \eqref{eq:small} proves
\eqref{eq:second}. With \eqref{eq:first}, Cauchy--Schwarz gives
\[
        \#\{n:T(n)>0\}\ge
                   \frac{(\sum_n T(n))^2}{\sum_n T(n)^2}\gg Z .
\]
Every one of these $n$ satisfies \eqref{eq:supply}.
\end{proof}

\section{Fitting the width inside an order}\label{sec:finish}

\subsection{An example}
Take $u=v=3$ and $q=5$ in the matrix construction. Then
$L=9$, $r=6$, $a=48$ and $n=51$. The primes $5$ and $17$
supply the quaternion matrices, and we can take $J_{48}$ to
be $X_3$ tensored with a Sylvester matrix of order four.
Lemma~\ref{lem:pair} gives $R(408,24)$.

For the other width we need a packet of length $204$ and
order $32$. The operations in Appendix~\ref{sec:packets} give
lengths $3=2\cdot1+1$ and $17=2\cdot8+1$ at order eight.
Their product gives length $102$. Double the length and take
four copies in direct sum to reach order $32$. The cyclic
substitution in Lemma~\ref{lem:dyadic} now gives $R(408,16)$.
Since $24+16=40$, we have $R(408,40)$. Lemma~\ref{lem:aux}
at $p=5$ gives $H(20)$ from $H(4)$, hence $H(40)$ by doubling.
Filling the classes gives order
\[
                         408\cdot40=64\cdot5\cdot51=16{,}320 .
\]

\subsection{The general count}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $x$ be sufficiently large and $M$ the least power of two
at least $(\log\log x)^{1/2}$. Take all primes in the set
\[
 \mathcal P=\{p:\exp(10\sqrt{\log x})\le p\le x^{1/10},
                         \ p\equiv1\pmod M,\ p\text{ prime}\}.
\]
For each $p\in\mathcal P$, Corollary~\ref{cor:largepower} at
$U=x$ gives $H(p-1)$. By Lemma~\ref{lem:aux} and doubling we
have $H(4p)$ and $H(8p)$. Moreover
\begin{equation}\label{eq:reciprocal}
        S=\sum_{p\in\mathcal P}\frac1p
                  \gg\frac{\log\log x}{M}\longrightarrow\infty .
\end{equation}
Indeed, on each full dyadic interval $[V,2V]$ in the indicated
range, \eqref{eq:sw} gives a reciprocal sum
$\gg1/(\varphi(M)\log V)$ uniformly since $M\le\log V$.
For $V=2^j$ the sum of $1/j$ from a constant times
$\sqrt{\log x}$ to a constant times $\log x$ is comparable to
$\log\log x$.

\step{Filling the classes.}
For each $p\in\mathcal P$ put $Z=x/(2048p)$. Since
$Z\ge x^{9/10}/2048$, Lemma~\ref{lem:supply} applies uniformly.
For each resulting odd $n$ we have $R(8n,b)$ with
\[
         b\le48\exp(2\sqrt{\log x}),\qquad \nu_2(b)=3 .
\]
Apply Lemma~\ref{lem:dyadic} with $N=4n\le x$ and $U=x$ to
get $R(8n,d_0)$ for a power of two
$d_0\le(\log\log x)^{o(1)}$. Thus $(b,d_0)\mid8$ and
$bd_0\le8p$ for all sufficiently large $x$.

Choose the least nonnegative $i$ with $ib\equiv8p\pmod{d_0}$.
Such an $i$ exists and $i<d_0$, so $8p=ib+jd_0$ for some
integer $j\ge0$. Adding widths and then filling with a Hadamard
matrix of order $8p$ gives
\[
                 R(8n,8p),\qquad H(64pn) .
\]
Since $n\le17Z$, the order is at most $(17/32)x$.

\step{Counting the products.}
Take each available $n$ just once at each $p$. We have
$\gg\sum_{p\in\mathcal P}x/(2048p)\gg xS$ pairs $(p,n)$.
Let $A(m)$ count the pairs giving $m=pn$. For each prime
divisor $p$ of $m$ there is only one possible $n$, so
\[
            A(m)\le\sum_{\substack{p\in\mathcal P\\p\mid m}}1 .
\]
Counting multiples of each prime and of each product of two
distinct primes gives
\[
       \sum_{m\le x}A(m)^2\le
       x\sum_{p\in\mathcal P}\frac1p+
       x\sum_{\substack{p,p'\in\mathcal P\\p\ne p'}}\frac1{pp'}
                                 \le x(S+S^2).
\]
By Cauchy--Schwarz and \eqref{eq:reciprocal},
\[
          \#\{m:A(m)>0\}\gg\frac{(xS)^2}{x(S+S^2)}
                           =x\frac{S}{1+S}\gg x .
\]
All these $m$ are odd and at most $x/64$, and each gives
$H(64m)$. Since $m\mapsto64m$ is injective, this proves both
assertions at every sufficiently large scale.
\end{proof}

\appendix
\section{The dyadic width}\label{sec:packets}

We need a partition of the columns at every length. We derive
it from the packet operations and the method of matching the
low binary digits in Kolpakov~\cite[Sections~2--4]{K}. Using
the five squares case of Drappeau and Shao~\cite[Theorem~1.1]{DS}
allows us to use a single recursion. The resulting bound is
weaker than Kolpakov's but suffices here.

All logarithms in this appendix are binary. Put
$P^*(z)=P(z^{-1})^\T$. A \emph{packet} of length $a$ and
order $k=2^w$, $w\ge1$, is a square polynomial matrix
\[
             P(z)=\sum_{i=0}^{a-1}P_i z^i,\qquad PP^*=2aI_k ,
\]
with the following coefficient condition. Use the same
balanced two-coloring on both axes. In each $P_i$ every row
has one sign in each column color and every column has one
sign in each row color. All other entries are zero. We call
$w$ the cost.

\begin{lemma}\label{lem:packet}
For a positive integer $t$ let $F(t)$ be the least cost
sufficient for every positive integer length below $2^t$.
With $\log^*$ counting logarithms down to at most two,
\[
                         F(t)=O(11^{\log^* t}) .
\]
In particular every positive integer $N\le U$ has a packet
of length $N$ and order $k\le(\log\log U)^{o(1)}$ as
$U\to\infty$, uniformly in $N$.
\end{lemma}

\subsection{Two operations}
The order-two Walsh matrix is a packet of length one.
Replication by direct sum increases the cost by any prescribed
nonnegative integer. Simultaneous permutations of both axes
allow any prescribed balanced coloring. Write $D_0,D_1$ for
the diagonal projections onto the two colors and put
$D(z)=D_0+zD_1$.

\step{Product.}
For packets $P,Q$ of lengths $a,b$ at the same order, the matrix
\[
                        P(z^{2b})D(z^b)Q(z)
\]
has length $2ab$ at that order. The Gram identity follows
from $DD^*=I$. The coefficient at $2bi+bc+j$, for
$0\le i<a$, $c=0,1$ and $0\le j<b$, is $P_iD_cQ_j$.
Every row selects one intermediate index of color $c$ and
obtains a signed row of $Q_j$. Starting from a column of
$Q_j$ gives the column condition. Taking $b=1$ doubles a
length at no extra cost.

\step{Insertion.}
For packets $P,Q$ of lengths $a,b$ at costs $w,v$ we can obtain
length $2a+b$ at cost $w+v+1$. Choose a packet $C$ of length
one at the order of $P$. Put
\[
     U=(CD(z^{a+b})P(z))\otimes I_{2^v},\qquad
     V=I_{2^w}\otimes z^aQ(z) .
\]
Writing $T^\#=z^{2a+b-1}T^*$, use the matrix
\[
                      \begin{pmatrix}U&V\\-V^\#&U^\#\end{pmatrix}.
\]
The two tensor factors commute, also after taking adjoints.
The upper right Gram block is $z^{-(2a+b-1)}(-UV+VU)=0$
and both diagonal blocks equal $(4a+2b)I$. Here $P^*P=2aI$
follows by squareness over the rational function field, and
likewise for $Q$.

On the two exterior intervals of length $a$ only the diagonal
blocks occur, with the same coefficient selection as in the
product operation. On the middle interval of length $b$ only
the other two blocks occur. Reversal exchanges the exterior
intervals and preserves the middle one. Color by the sum modulo
two of the tensor colors, ignoring the block. In each coefficient
row or column one tensor index stays fixed and the other sees
one sign of each color, as required.

In particular $F(t)$ is finite. We have lengths one and two
and can repeatedly add two by insertion.

\subsection{One recursion}

\begin{proof}[Proof of Lemma~\ref{lem:packet}]
Fix $t$ sufficiently large and put $B=\lceil C_0\log(2t)\rceil$
for a sufficiently large absolute constant $C_0$. Write
$f=F(B)$ and $w=5f+4$. We will prove
\begin{equation}\label{eq:rec}
                          F(t)\le11F(B)+12 .
\end{equation}

\step{Allowing excess length.}
For any positive integer $m$ with $s\le t$ bits we can make
a packet of length $2^e m$ at cost $w$ with $0\le e\le s/32$.
For $s\le B$ take $e=0$. Otherwise the theorem of Drappeau
and Shao~\cite[Theorem~1.1]{DS} with $k=2$ writes $m$ as a
sum of at most five positive squares all of whose prime
factors are at most $s^\kappa$ for some absolute $\kappa$.
Indeed the prime factors of the squares are those of their
roots, and any zero terms may be dropped.

In each square group the prime factors with multiplicity,
closing a group as soon as its product reaches $2^{64}$.
A final shorter group may be left alone. For the square one
take a single factor one. Each group product is at most
$2^{64}s^\kappa<2^B$. If there are $g$ groups then
$64(g-1)<s$. At cost $f$ take the packet product of the $g$
exact lengths. This gives the square multiplied by $2^{g-1}$.

Take $e=1+\max(g-1)$ over the summands, so $e\le s/32$ for
large $s$. By doubling, arrange the first square at exponent
$e$ and each other square at exponent $e-1$. Insert the others
in turn as the $a$ in $2a+b$. The resulting length is $2^e m$
at cost at most $5f+4=w$.

\step{Reducing the excess.}
For any odd $h$ with $s\le t$ bits we can make $2^e h$ with
$e\le\lceil\log t\rceil$ at cost at most $2w+3$. We may
assume $s>B$. Let $R$ be the largest power of two at most $s/4$,
so $s/8<R\le s/4$. Starting at the integer $P=1$, successively
correct the low digits for $a=1,2,4,\ldots,R/2$. Given
$P\equiv h\pmod{2^a}$, write
\[
          hP^{-1}\equiv1+2^a d_a\pmod{2^{2a}},
                  \qquad 0\le d_a<2^a ,
\]
and multiply $P$ by the representative $1+2^a d_a$. This
gives agreement modulo $2^{2a}$ at the next step.

If $d_a>0$, the first step gives a packet for $d_a$ with
excess at most $\lfloor a/32\rfloor\le a-1$. Double to length
$2^{a-1}d_a$ and insert around one. Thus every correction
factor has an exact packet at cost at most $w+2$, including
the case $d_a=0$.

At the end $P\equiv h\pmod{2^R}$ and
\[
                     \log P\le\sum_a2a=2R-2<s-1 .
\]
The product of the packets for the correction factors has
length $2^eP$ with $e\le\log R$, using length one for an
empty product. Since $P<2^{s-1}\le h$, the integer
$M=(h-P)/2^R$ is positive and has at most $s$ bits. Its
allowed excess $s/32$ is less than $R$, so we may double
up to length $2^{e+R-1}M$. Inserting this around $2^eP$
gives $2^eh$ at cost at most $(w+2)+w+1$.

\step{Recovering the exact length.}
For an odd target $n<2^t$ take $b$ to be its least positive
residue modulo $2^{1+\lceil\log t\rceil}$. Since
$1+\lceil\log t\rceil\le B$, this length costs at most $f$.
If $n=b$ we are done. Otherwise write $n-b=2^j h$ with $h$
odd. As $j-1\ge\lceil\log t\rceil$, the preceding construction
for $h$ can be doubled to length $2^{j-1}h$. Insert around
$b$. The cost is at most $2w+3+f+1=11f+12$. Even targets
follow by doubling, proving \eqref{eq:rec}.

\step{Size.}
Stop \eqref{eq:rec} below a sufficiently large fixed constant.
The depth is at most $\log^*t+O(1)$. Indeed, for fixed
$K>2C_0+2$, any input at most $Ky$ has next argument at most
$\lceil C_0\log(2Ky)\rceil\le K\log y$ for sufficiently
large $y$. Iterate this comparison with $y=t,\log t,\ldots$.
Summing the resulting geometric series gives
$F(t)=O(11^{\log^*t})$.

Finally $11^{\log^*y}=o(y)$, as follows by iterating
$11\log y\le y/2$ down to a fixed threshold. Taking three
logarithms first gives $11^{\log^*U}=o(\log\log\log U)$.
Applying the cost bound with $t=\lfloor\log U\rfloor+1$
and exponentiating gives $k\le(\log\log U)^{o(1)}$.
\end{proof}

\section*{Acknowledgment of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in developing the
mathematical arguments, searching the literature, preparing the
manuscript and checking the proofs and finite examples.

\end{document}